\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{The square-root threshold for sketchable metrics}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  A sketchable metric admits a bounded communication test for near
versus far at every scale. We characterize the changes of distance
that guarantee a bounded-distortion embedding of every such metric
into $L_1$. The transformed distance must grow more slowly than the
square root by a fixed power over long ratios of scales. At equality
the worst distortion is of order $\sqrt{\log\Phi}$ for aspect ratio
at most $\Phi$. This settles the remaining power range in a question
of Khot and Naor. On every finite interval one example attains the
optimal distortion up to constants for all metric-preserving
transformations and all finite target exponents simultaneously.
The proof transfers cuts on a quotient of sign blocks to Gaussian
space, where separate spectral gaps give a square sum of movements
controlled by one perimeter.

We also determine the cost of combining Hilbert threshold maps
on finite groups with bi-invariant metrics. At bounded threshold
constant and element orders at most $E$, the worst loss into
$L_1$ has order $\sqrt{\log E}$. On each interval a single
abelian group witnesses the bounds for every transformation
and every finite target exponent. For the upper bound it
suffices to control element orders modulo a normal product of
nonabelian simple groups. Such products themselves have bounded
loss into each fixed $L_q$ below two. For $2\le q<\infty$ the
worst loss on $r$ factors has order $(\log r)^{1/q}$ as $r$
grows. This order holds on every prescribed product of $r$ such groups.

\end{abstract}

\section{Can one mile be counted at every resolution?}

Suppose Alice and Bob can tell whether they are near or far by
exchanging a few bits. They may use a different test at each
distance scale. Can one map record all those answers in the
geometry of its image?

Imagine testing at resolutions one, two, four and eight miles.
At resolution eight the squared movement of a one-mile step
can be of order $1/8$. To represent the square root of eight
we multiply lengths at this resolution by $\sqrt8$. This
exactly cancels the saving.
\[
\begin{array}{c|cccc}
 \text{resolution }R&1&2&4&8\\ \hline
 \text{squared movement budget }1/R &1&1/2&1/4&1/8\\
 \text{after weighting by }(\sqrt R)^2&1&1&1&1
\end{array}
\]
This is the bill for one particular construction. Why should
an arbitrary embedding into $L_1$ have to pay it? A cut can
distinguish points at many scales at once.

\subsection{The answer on a finite interval}
A function \(\psi:[0,\infty)\to[0,\infty)\) is metric preserving if \(\psi\circ d\) is a metric for every metric \(d\). We write \(c_q(X,d)\) for least distortion into \(L_q\). Fix \(s>0\) and an integer \(m\ge0\). Put \(s_j=2^js\). Define

\[ \mathcal C_b(\psi;s,m)=
 \max_{0\le j\le m}
 \left(\sum_{i=j}^m
   \left[\frac{\psi(s_i)}{2^{(i-j)/2}\psi(s_j)}\right]^b
 \right)^{1/b}.\]

\begin{statementblock}{Theorem}{interval}{The interval profile}

Consider metrics with nonzero distances in \([s,2^ms]\). At every \(r>0\) suppose a public-coin protocol exchanges at most \(B\) bits including the answer and distinguishes \(d\le r\) from \(d>Ar\) with error at most \(1/3\) on each promised pair, \(A\ge1\). The protocol may depend on \(r\). For every fixed \(1\le q<\infty\), set \(b=\max(2,q)\). Then

\[ c_q(X,\psi\circ d)\lesssim_{A,B,q}\mathcal C_b(\psi;s,m).\]

Conversely one finite metric per interval, admitting simultaneous sketches with absolute budgets, satisfies the reverse inequality up to a constant depending only on \(q\), \textbf{for all \(\psi,q\) at once}.

\end{statementblock}

There is no monotonicity, continuity or concavity hypothesis. The maximum over starting scales matters because the worst loss can occur entirely at the large end of an interval.

For arbitrary endpoints use the two enclosing dyadic lengths obtained by rounding the logarithm of their ratio up and down. Adding a final term changes the expression by at most an absolute factor, since \(\psi(2x)\le2\psi(x)\).

For example \(\psi(x)=\sqrt{x}\) contributes one at every level. With \(\psi(x)=x^{1/4}\) each successive squared term is smaller by a factor \(1/\sqrt2\). Even a correction such as \(\sqrt{x}/\log(e+x)\) at large \(x\) cannot yield a uniform bound if used in a metric-preserving transform. Start sufficiently far out and the logarithm changes arbitrarily little across any prescribed finite number of doublings.

Here distortion is the ratio of the largest expansion to the
smallest. A simultaneous sketch allows each party to send one
message based only on its point and public randomness. A referee
decides from the messages and that randomness. We first work on
finite spaces and then pass to general ones.

\subsection{The borderline case}

Khot and Naor~\cite[Question~3 and Fact~6]{kn} ask about
embeddings of finite sketchable metrics into $\ell_{1-\varepsilon}$.
Their obstruction above the half power loses its force at
equality. Our answer is positive for $1/2<\varepsilon<1$
and negative at equality. The worst distortion of the square
root into $L_1$ grows as $\sqrt{\log\Phi}$ for aspect ratio
$\Phi$ at fixed sufficiently large sketch budgets. An arbitrary
metric-preserving transform works uniformly precisely when its
growth over all long ratios has a strict power saving below
the square root.

The key is a square sum for Gaussian perimeter. Compare
Naor and Young's vertical perimeter inequality~\cite[Theorem~3]{ny}.
Here we start with separate spectral gaps for orthogonal
involutions. We need the sum of squared movements for a single
cut, even if the involutions do not commute.

Section~\ref{sec:thresholds} applies the same argument to
distances invariant under both translations on a finite group.
Suppose one Lipschitz map per scale into Hilbert space suffices
with bounded loss. A single map into $L_1$ then costs order
$\sqrt{\log E}$ in the worst case when every element has order
at most $E$. The example starts with a binary group whose square-root
metric embeds in $L_1$ with bounded distortion. Filling in between those points forces
the extra loss. In Section~\ref{sec:simple} we show that direct
products of nonabelian simple groups behave differently. If
such a product is normal one may measure orders in the quotient
alone, even when conjugation permutes the factors.
A single such simple group even has bounded loss into Hilbert
space, but direct powers of $A_5$ need not. With $r$ simple
factors the worst Hilbert distortion has order $\sqrt{\log r}$
as $r$ grows. Two random matchings between successive levels
of a graph suffice for the lower bound. The upper bound uses
the supports of permutations to avoid paying separately for
every length scale within one factor.

\subsection{Why replace bits by blocks?}

First we put short generators and a long movement at each scale
in a binary group. A character cannot detect all those long
movements cheaply. Yet the square root on this group embeds
well in $L_1$. The obstruction for characters is quadratic and
a cut pays only its probability of disagreement.

To bridge that gap we replace every generator by a block of
signs. Reversing a block performs the generator. Translating
its indices costs nothing, an idea related to the translation
quotient discussed in~\cite{kn}. This symmetry spreads the
influence of a cut over the whole block. Independent signs
then allow us to transfer the cut to Gaussian space. Two random matchings per level suffice for
both the binary group here and the simple groups at the end.

The proof has two independent sides. For the upper bound start
at the following construction. For the obstruction start at
the binary group. The two sides meet when we sum over scales.

\subsection{A protocol at one scale}

For $r=5s$ fix the public randomness. Each accepting leaf is a
rectangle. Record on each side which accepting rectangles contain
that input on their respective sides. Pad the protocol to depth
$B$. At each node multiply all coordinates below it on the
\emph{receiving} side by $1/\sqrt2$. The speaker keeps only one
child and the receiver averages squared norms. Induction gives
norm at most one. Take the orthogonal sum over deterministic
trees with square-root probability weights. The resulting
vectors $a_x,v_z$ have inner product $2^{-B/2}$ times the
probability of answering near.

For $d(x,y)\ge12As$ the unit direction of $a_x-a_y$ therefore
separates the vectors indexed by $B(x,5s)$ and $B(y,5s)$
with margins $\pm 2^{-B/2}/6$. This remains true after convex
averaging separately in each ball. For $t\ge0$ let $h_t(x)$
be the vector of least norm in the convex hull over $B(x,t)$
and put $b_t(x)=\|h_t(x)\|^2$. Projection gives
$\|v-h_t(x)\|^2\le\|v\|^2-b_t(x)$ for every vector in that hull.
At $\delta=d(x,y)$ both minimizers belong to the hull at $x$
of radius $t+\delta$. Compare through its minimizer, then
average with the same argument centered at $y$. We obtain
\[
 \|h_t(x)-h_t(y)\|^2\le
 2\sum_{z\in\{x,y\}}\big(b_t(z)-b_{t+\delta}(z)\big).
\]
Integrating on $[0,s]$ cancels all but the ends. Under normalized
measure the squared distance in the resulting Hilbert space is
at most $4\min(1,\delta/s)$. For $\delta\ge12As$ it is at
least $2^{-B}/9$ by separation.

\section{One layered graph for all scales}\label{sec:layers}

We need many long translations that a single cheap step
can detect. Each translation changes a whole level of bits.
One step chooses a site at the last level and changes bits
only among its ancestors. A last site must have few ancestors
on each level, so the step stays cheap. Every earlier site
must have many descendants, so the step can find it. The
same two facts give the simple group examples in
Section~\ref{sec:simple}.

Take $m+1$ levels numbered $0,\ldots,m$, each with $n=2^m$
sites. Join each level to the next by two perfect matchings.
We need the following expansion in both directions. For any $k$
sites on one level, the number reachable $j$ levels away by
moving only in the chosen direction is at least
\[
                    c\min(n,2^j k) .                          \tag{L1}
\]
The reverse bound with constant one holds automatically.

\paragraph{Choosing the matchings.}
Use the identity and an independent uniform permutation at each
step. Fix a starting set and a direction. After $i$ steps let
$b_i$ be the number reached and write $b_{i+1}=2b_i-Z_i$.
The overlap $Z_i$ has the law of the intersection size of a
uniform $b_i$-subset with a fixed one, given the past.
Consequently for $t\ge0$,
\[
 \mathbb E[(1+t)^{Z_i}\mid\text{past}]
 \le (1+t b_i/n)^{b_i}\le \exp(t\,4^i k^2/n).
\]
Indeed each specified $p$-subset is included with probability
at most $(b_i/n)^p$. The same calculation uses inverse permutations
in the reverse direction. For a fixed list of steps, sum their
deterministic exponents $4^i k^2/n$ to get $u$. Iterating the
bound and taking $1+t=v/u$ gives probability at most
$(eu/v)^v$ that their total overlap reaches $v\ge u$.

Let $x=n/k$ be sufficiently large, and only consider steps
starting at $2^i k\le\delta n$ for a small absolute $\delta$.
For early steps $2^i\le x^{1/4}$, the sum $u$ is at most
$2k/\sqrt x$. Except with probability at most $x^{-4k}$ their
total overlap is at most $8k$. Through these steps
$b_i/(2^ik)\ge 2^{-8}$ because each ratio is multiplied by
$1-Z_i/(2b_i)\ge 2^{-Z_i/k}$ using $b_i\ge k$.
For each later step put $p=2^i/x$. Except with probability
at most $x^{-4k}$ we have
\[
        Z_i\le 2^i k\,p^{1/4}.
\]
Indeed $u=2^ikp$ for this step and the bound on the right is
at least $k x^{1/16}$, while $ep^{3/4}\le 1/2$ for small
$\delta$. The total subsequent decrease of $b_i/(2^i k)$ is
at most $\sum p^{1/4}/2\le 2^{-9}$ by choosing $\delta$ small
enough. Beyond these steps use monotonicity of $b_i$.

There are at most $(ex)^k$ starting sets of size $k$ per level.
The sum of the failure probabilities over both directions,
starting levels, steps and all $k$ with $x$ sufficiently large
is $o(1)$ as $m$ grows. Indeed after counting sets we need at most
$O(m^2)\sum_{k} x^{-2k}$, splitting at $k=\sqrt n$.
For bounded $x$ the inequality $b_i\ge k$ suffices.
For the remaining bounded values of $m$ take identical matchings
and decrease $c$. This proves (L1).

\paragraph{The metric.}
Put a bit at every site. For two arrays let $p_i$
be the fraction of level $i$ sites with at least one difference
among their descendants, including themselves. Set
\[
              d=\max\{1,\max_i 2^i p_i\},\qquad D=\sqrt d
              \quad\text{on distinct arrays}.
\]
Each $p_i$ averages equality tests, so $d$ is a bi-invariant
metric. A single site can affect many earlier levels, but its
ancestors can grow by at most a factor two per level.

For $R\le1$ test equality of the whole array. At threshold $1<R\le\sqrt n$ take the first $i$ with
$2^i\ge R^2$. Draw a Poisson number of uniform sites at level
$i$ with mean $2^i/R^2$ and record the joint label of all
their descendants. Disagreement has probability
$1-\exp(-2^i p_i/R^2)\le d/R^2$. If $d\ge R^2$, some
$j\ge i$ satisfies $2^j p_j\ge R^2$. Apply (L1) to the
$np_j$ sites at level $j$ with a difference among their
descendants. Their ancestors at level $i$ give
$p_i\ge c\min(1,2^{j-i}p_j)\ge cR^2/2^i$.
Thus the random unit basis vectors of these labels in $L_2$,
scaled by $R/\sqrt2$, give an absolute threshold constant.
For a binary array, use the parity of a uniform subset of
the observed bits. Its disagreement probability is half
the label disagreement probability. At $R^2=2^i$ we thus
have a random character $\chi$ of the array group $G$ with
\[
 \Pr[\chi(x)=-1]\lesssim\min(1,d(x,0)/2^i)
 \quad\text{and}\quad
 \Pr[\chi(x)=-1]\gtrsim1\quad\text{if }d(x,0)\ge2^i .
\]
At level zero use the whole array. These tests also give
constant-cost sketches for $d$. Given a near radius $s$,
test at $R^2=C s$ for a sufficiently large constant $C$,
using equality if $Cs\le1$. Above the diameter the far case
is empty. A constant number of independent trials distinguishes
the two promises.

\paragraph{A cheap step sees every level.}
Let $Y$ consist of
independent uniform bits on all ancestors of a uniform site at
level $m$, including itself, with zeros elsewhere. Every realization
has $d$-length at most one because the full ancestor set has
at most $2^{m-i}$ sites at level $i$ and is closed under ancestry.
Flipping all bits at level $i$ gives an element $g_i$ of
$d$-length $2^i$. Every character odd on $g_i$ uses some site
of level $i$. By (L1) at least a fraction $c2^{-i}$ of the
final level descends from that site. Conditional on reaching
one of them the character is unbiased on $Y$. Thus
\[
             \Pr[\chi(Y)=-1]\ge (c/2)2^{-i}
                     \quad\text{if }\chi(g_i)=-1.             \tag{L2}
\]

\paragraph{A short list of steps.}
Later each step will require its own block, so we count
the steps explicitly. At each final site there are fewer
than $2n$ ancestors including the site itself. Choose $128n$
assignments to these bits so that every nonzero parity is
odd at least a quarter of the time. Independent assignments
work with positive probability. The failure probability for
one parity is at most $e^{-16n}$ by Hoeffding's inequality,
and there are at most $n 2^{2n}$ tests. Append $128n$
zero assignments per site. Write $q_1,\ldots,q_N$ for the
resulting multiset in $G$, where $N=256\cdot4^m$.

Every step has cost at most one. Every nontrivial character
uses some site and that site has a descendant on the last
level, so the steps span $G$. By (L2) and the padding, the
fraction $\beta_\chi$ of steps detected by a character satisfies
\[
    \beta_\chi\le1/2,\qquad
    \beta_\chi\ge c_0\,2^{-i}\quad\text{if }\chi(g_i)=-1
                                                        \tag{L3}
\]
for an absolute $c_0>0$. In fact the assignment list retains
at least a quarter of the old detection probability.
Summing from the first detected index shows that
$\sum_{i=1}^m2^{-i}[\chi(g_i)=-1]\le2\beta_\chi/c_0$.
We will need only the individual bounds in (L3).

Hereafter $n$ denotes the length of a sign block, independent
of the number of sites in a level.

\section{Replacing a generator by a block of signs}\label{sec:1}

We use \hyperref[sec:layers]{the binary groups} for the short generators and the detection bound.

Take \(N\) blocks indexed internally by \(\mathbb F_2^\ell\), of length \(n=2^\ell\). Write \(R^a\) for translating the indices by \(a\) and normalize each sign vector to length one. A good block has \(|\langle u,R^a u\rangle|\le n^{-1/3}\) for all nonzero shifts. We work only with good blocks. The next section specifies a distribution for which almost all tuples are good.

Let \(Q:\mathbb F_2^N\to G\) send basis vectors to the generators. Use the metric on good tuples modulo independent translations and the block sign flips in \(\ker Q\) given by

\[ D(u,v)=\min_{a,b}
 \left\{\sum_j h(u_j,(-1)^{b_j}R^{a_j}v_j)+d(Qb,0)\right\},\]

where \(h\) is Hamming fraction. Composing alignments proves the triangle inequality and zero distance is precisely the stated equivalence. A block sign change representing \(g\) is denoted by \(u^g\). For each pair choose the cheapest alignment in each block allowing either sign, at total Hamming cost \(H=\sum h_j\). Call the resulting sign syndrome \(g\). Then

\[ D(u,v)\asymp H+d(g,0),\quad D(u,u^g)\asymp d(g,0).\]

Indeed two alignments of a block with opposite signs cost together at least \((1-n^{-1/3})/2\) by goodness. Changing \(s\) signs alters the syndrome distance by at most \(s\). Compare the cheapest local alignments to a minimizing pair in the display, noting \(H\le D\).

\subsection{Translation invariants at small and large distances}\label{translation-invariants-at-small-and-large-distances}

Map a single block to the normalization \(F(u)\) of \(\sum_a(R^a u)^{\otimes 11}\). This map is odd and shift invariant. Its unnormalized squared norm divided by \(n\) is \(1+O(n^{-8/3})\). For aligned \(u,v\) write \(r_a=\langle u,R^a v\rangle\) with \(r_0=\max_a |r_a|=1-2h\). The inner product of the normalized images is \(\sum_a r_a^{11}\) divided by \(1+O(n^{-8/3})\). The Gram matrix of \((R^a v)^{\otimes 4}\) has absolute off-diagonal row sums at most \(n^{-1/3}\), hence \(\sum_a |r_a|^8\le 1+n^{-1/3}\). If \(h\) is bounded below, the absolute inner product is at most \((1+o(1))r_0^3\). For small \(h>0\) all other \(|r_a|\) are at most \(n^{-1/3}+2h\) by counting changed signs. For \(h\le n^{-1/3}\) the sum of their absolute eleventh powers is at most \(n(n^{-1/3}+2h)^{11}=O(n^{-8/3})\). For \(h>n^{-1/3}\) the eighth moment gives \(O(h^3)\). As \(h\ge1/n\) when nonzero, for sufficiently large \(n\) this proves

\[ 1-|\langle F(u),F(v)\rangle|\asymp h,\qquad
 1-\langle F(u),F(v)\rangle\lesssim h .\]

At zero the two aligned vectors coincide.

\subsection{Why the quotient is still sketchable}

The public bits in Section~\ref{sec:layers} give weights
$w_\chi\ge0$ with
\[
       \sum_\chi w_\chi[\chi(g)=-1]\asymp \sqrt{d(g,0)} .
\]
Give the law at level $i$ mass $2^{i/2}$ and sum over
$0\le i\le m$. Split the upper sum at $2^i=d(g,0)$.
The last level at or below that distance supplies the
lower bound for $g\ne0$.

We have to remember both the unsigned mismatch $H$ and
the cost of undoing the signs. The direct sum of the tensors
$F(u_j)^{\otimes 2}$ realizes $H$ up to constants as a
squared Hilbert distance. Its square root is again a squared
Hilbert distance. Indeed, for squared Euclidean distances $r$
the kernel $e^{-zr}$ is positive semidefinite by diagonal
scaling and the exponential series on inner products. Integrate
$2(1-e^{-zr})$ against $z^{-3/2}\,dz$ and rescale.

For the sign cost add the squared distances of the maps
\[
      \sqrt{w_\chi}\bigotimes_{j:\chi(q_j)=-1} F(u_j).
\]
These descend to the quotient. A flip in $\ker Q$ acts with
sign one. After best alignment the unit tensor inner product
differs from one by at most
$C\min(1,\sum_{j:\chi(q_j)=-1} h_j)$ by telescoping.
Undoing the alignment multiplies it by $\chi(g)$.

To sum these errors draw independent Poisson counts of means
$h_j$ and add the corresponding generators with those
multiplicities. The probability that $\chi$ detects the sum
is comparable to the displayed minimum. The expected distance
of the sum from zero is at most $H$, so the weighted sum of
errors is $O(\sqrt H)$ by the character formula and Jensen.
Thus the signed contribution is
$4\sum_\chi w_\chi[\chi(g)=-1]+O(\sqrt H)$.
If $d(g,0)$ is much larger than $H$ this gives the lower
bound. Otherwise the unsigned part suffices.

Consequently the squared distances $r$ of one Hilbert map
lie between $\sqrt D$ and $C\sqrt D$ after rescaling.
For near radius $s>0$ take unit vectors with inner products
$\exp(-r/(C\sqrt s))$. These are at least $e^{-1}$ for
$D\le s$ and below $e^{-2}$ for $D>4C^2s$.
Each party sends the sign of its projection on a common
public Gaussian vector. The disagreement probability is
the angle divided by $\pi$, so a fixed number of independent
bits gives error at most $1/3$ on every promised pair.

\section{Independent signs suffice}

We need two properties of the block distribution. Almost every
tuple must be good and every invariant cut must have small
individual influences after smoothing. We do not optimize the
number of points. This lets us use the full Boolean cube.

Take $1/N\le t\le1$, $\ell=N^3$, $n=2^\ell$ and independent uniform
signs on all sites. For a nonzero translation the autocorrelation
is the average of $n/2$ independent signs on disjoint pairs.
The chance that any block is bad is at most
$2Nn\exp(-c n^{1/3})=O(N/n)$.

For a cut $f$ with values zero and one write $S_a(f)$ for its
probability of changing when each sign flips at rate $1/2$
for time $a$ from stationarity. A Walsh monomial on $w$ sites
then has multiplier $e^{-aw}$. We will use only cuts invariant
under translations within each block and flips in $\ker Q$.

\subsection*{The transfer estimate}

There is a smooth Gaussian function $u$ with the same symmetries,
values in $[0,1]$ and $|\nabla u|\lesssim 1/\sqrt t$ such that
for every block sign flip $g$,
\[
\begin{aligned}
 \mathbb E u(1-u)&\lesssim S_{2t}(f)+N^{-3},\\
 \|u-u\circ g\|_1&\ge \|f-f\circ g\|_1-C S_{2t}(f)-O(N^{-3}).
\end{aligned}
\]
Each norm uses the measure of its own space.

Smooth $f$ for time $t$ and discard degrees above
$k=\lceil 20N\log N\rceil$. The discarded second norm is at
most $N^{-20}$. Call the remaining multilinear polynomial $P$.
Its second norm is at most one under every mixture of independent
signs and standard Gaussian coordinates. The squared second
norms of its coordinate derivatives sum to at most $k$ by
orthogonality, and each is at most $k/n$ by translation symmetry.

Under uniform signs the mean squared distance of $P$ to $[0,1]$
is at most $N^{-40}$. Convolve this scalar squared-distance
function with a smooth even probability density of fixed shape
at width $\delta=N^{-6}$. Its derivative was Lipschitz, so
the uniform error is $O(\delta^2)$ and the third derivative is
$O(1/\delta)$. Switch coordinates one at a time. In $a+xb$
the first two moments of $x$ match. Taylor's formula bounds the
change by $C\|b\|_4^3/\delta$. The inequality
$\|a+xb\|_4^2\le\|a\|_4^2+3\|b\|_4^2$ follows by expansion and
Cauchy--Schwarz, giving $\|b\|_4\le3^{k/2}\|b\|_2$ by induction.
Thus the total change, including smoothing, is at most
\[
 C\big(\delta^2+\delta^{-1}3^{3k/2}k\sqrt{k/n}\big)
 =O(N^{-12}).
\]
Clipping $P$ to $[0,1]$ now costs $O(N^{-6})$ in Gaussian
second norm.

Apply Gaussian smoothing $T_t$ as defined below to the clipped
polynomial. This gives $u$ and its gradient estimate by kernel
differentiation. Before clipping, the two smoothings together
multiply each retained coefficient by $e^{-2tw}$. The mean
is preserved. Loss of second moment is bounded by
\[
 2\sum_S(1-e^{-2t|S|})|\widehat f(S)|^2+N^{-40}
 = S_{2t}(f)+N^{-40}.
\]
Each monomial has the same flip sign in both spaces, so the
squared movement loses at most four times the second-moment
loss. Clipping changes these estimates by $O(N^{-6})$.
Boolean movement equals squared movement, and absolute movement
dominates squared movement on $[0,1]$. This proves both estimates.

\subsection*{A probability distribution on cuts}

An $L_1$ metric of diameter at most $L$ on a finite set is a
finite sum of weighted cuts, by thresholding and grouping.
Take independent Poisson counts with means equal to the weights
divided by $L$. The parity of the sampled cuts separates points
at distance $a$ with probability $(1-e^{-2a/L})/2\asymp a/L$.
This bounds the total weight we must transfer, even when an
initial cut decomposition has many tiny terms.

\section{A square sum from separate spectral gaps}\label{a-square-sum-from-separate-spectral-gaps}

One rotation at a time, the usual smoothing argument bounds the movement of a cut by its perimeter times a length. The question is whether \textbf{all} the normalized movements can be large at once. We will charge a large movement to one of three losses. They are the loss in averaging gradients, the error of approximating a cut locally by a halfspace, and the probability of crossing the cut twice along a short arc. All three have finite total cost.

Write \(\gamma\) for standard Gaussian probability in any finite dimension. For \(Z\) standard Gaussian set \(T_t f(x)=\mathbb E f(e^{-t}x+\sigma_t Z)\), \(\sigma_t=\sqrt{1-e^{-2t}}\). All norms and integrals below use Gaussian probability unless specified. Write \(P_t(f)=\int|\nabla T_t f|\) and \(P(f)=\sup_{t>0}P_t(f)\).

\textbf{Gaussian square sum.} Let \(K\) be a subgroup of the orthogonal group. Let \(g_i\) be orthogonal involutions normalizing \(K\), with positive lengths \(r_i\) increasing by a factor at least \(\sqrt2\) at each step. For every smooth bounded \(K\)-invariant \(v\) with bounded gradient assume, separately for each \(i\),

\[ \|v-v\circ g_i\|_2^2\le r_i^2\int |\nabla v|^2 .\]

For every \(K\)-invariant indicator \(f\),

\[ \sum_i \frac{\|f-f\circ g_i\|_1^2}{r_i^2}\lesssim P(f)^2. \tag{G1}\]

The constant is absolute. The involutions need not commute. It suffices to prove the assertion for finite lists. By integrating level sets and using the Euclidean triangle inequality, the same conclusion holds for smooth bounded real functions with bounded gradient, with \(\int|\nabla f|\) on the right before squaring.

\subsection{What one gap buys}\label{what-one-gap-buys}

Gradient commutation gives \(P_{s+t}(f)\le e^{-t}P_s(f)\). We may suppose \(0<P=P(f)<\infty\). For an indicator \(b\), put \(S_b(\alpha)=\mathbb E|b(Y)-b(Y\cos\alpha+Z\sin\alpha)|\) for independent standard \(Y,Z\). Then

\[ S_b(\alpha)\le \sqrt{2/\pi}\,\alpha P(b)\qquad(0\le\alpha\le\pi/2).\]

Indeed use \(T_s b\) first, integrate along the arc and send \(s\) to zero. Velocity is standard Gaussian independent of position. In particular any rotation moves \(b\) by at most \(C P(b)\) by comparison through an independent point. This also handles \(P=0\).

Fix \(g=g_i\), \(r=r_i\). For any invariant indicator \(b\) (invariance here and below means under \(K\)), we have \(\|b-b\circ g\|_1\lesssim rP(b)\). For \(r\le1\) insert \(T_{r^2} b\) and its translate in the squared \(L_2\) movement. The two errors are bounded by \(C rP(b)\) by Jensen and the arc estimate. The middle squared norm is at most \(r^2\int |\nabla T_{r^2} b|^2\lesssim rP(b)\) by the hypothesis and \(\|\nabla T_{r^2}b\|_\infty\lesssim1/r\) from differentiating the Gaussian kernel. For \(r>1\) use the independent point.

Consequently, for invariant smooth \(w\) with bounded gradient and \(w\circ g=-w\),

\[                         \|w\|_1\lesssim r\int|\nabla w|. \tag{G2}\]

Apply the indicator estimate to all superlevel sets and integrate. Here and in (G1) the integrated perimeter is at most \(\int|\nabla w|\). To see this, replace each threshold by a linear ramp of width \(\epsilon\), use gradient commutation at fixed positive time and integrate over thresholds. The ramp derivatives integrate to one. Use Fatou as \(\epsilon\) decreases to zero, then monotone convergence as the smoothing time decreases to zero. Piecewise linear ramps may first be smoothed in their scalar argument.

\subsection{A halfspace seen from a random center}\label{a-halfspace-seen-from-a-random-center}

Fix \(t>0\), \(q=\sqrt{e^{2t}-1}\), \(u=T_t f\), \(z=\Phi^{-1}(u)\), where \(\Phi,\phi\) are the standard normal distribution and density. Write \(I(u)=\phi(z)\), zero at the endpoints. At each \(x\) let \(n\) be the unit direction of \(\nabla u(x)\), arbitrary if zero. Compare the local cut \(f(e^{-t}x+\sigma_t Z)\) with \([\langle n,Z\rangle\ge-z]\). They have the same mean. Write \(e(x)\) for their disagreement probability. Kernel differentiation gives \(q\nabla u=\mathbb E[Z f(e^{-t}x+\sigma_t Z)]\). Thus

\[ b(x)=I(u)-q|\nabla u|\ge0,\qquad e(x)^2\lesssim I(u)b(x).\]

Indeed \(b\) integrates \(|\langle n,Z\rangle+z|\) on the disagreement event. Since \(e\le2\Phi(-|z|)\lesssim\phi(z)/(1+|z|)\), a band of radius \(c e/\phi(z)\) around \(-z\) has probability at most \(e/2\) for small absolute \(c\). The remaining disagreement pays that radius.

Put \(D_t=\int b/(qP)\). We need

\[ \int I(u)\le qP,\qquad
 \int e\lesssim qP\sqrt{D_t},\qquad
 \int_0^\infty D_t\,d\log q\le1. \tag{G3}\]

Since \(I''=-1/I\), Gaussian integration by parts gives \(\partial_t\int I(u)=\int|\nabla u|^2/I(u)\le P/q\). The initial value is zero and \(dq/dt=e^{2t}/q\). This proves the first estimate and Cauchy-Schwarz gives the second. For the third, differentiate \(\int I(u)/(qP)\) with respect to \(\log q\). Its negative derivative is \(\int(I(u)-e^{-2t}q^2|\nabla u|^2/I(u))/(qP)\ge D_t\). All differentiations follow first for \(\epsilon+(1-2\epsilon)f\). The bound \(q|\nabla u|\le I(u)\) persists by the same first-moment maximization. Pass to the limit in the integrated identities using \(P/q\) near zero. The normalized integral stays between zero and one in the limit.

\subsection{Why a fixed central band suffices}\label{why-a-fixed-central-band-suffices}

A local halfspace may put almost all its mass on one side. Dividing by its small boundary density would cost a scale-dependent factor. We will instead count returns along Gaussian arcs.

For a rotation \(g\) write \(M=M_g=\|f-f\circ g\|_1\). Couple \(X=e^{-t}Y+\sigma_t Z\) with \(Y\) standard and \(Z\) independent. Given \(X=x\), \(Y\) has the local law above. Denote conditional disagreement of \(f(Y),f(gY)\) by \(m_g(x)\). Write \(v=u\circ g\). Take \(\cos\alpha=e^{-2t}\) with \(2\alpha\le\pi/2\), and put

\[ B(\alpha)=2S_f(\alpha)-S_f(2\alpha)\ge0.\]

For a large \textbf{fixed} \(T\), let a center be extreme if both \(z(x),z(gx)\) exceed \(T\) or both are below \(-T\). Then

\[                 \int_{\rm extreme}m_g\le M/4+C B(\alpha). \tag{G4}\]

To prove this fix a disagreement point \(Y=y\). Exactly one of \(h=f,f\circ g\) equals one at \(y\). On a lower extreme center \(T_t h(X)<\Phi(-T)\). Conditional on \(y\) the variable \(\Phi^{-1}(T_t h(e^{-t}y+\sigma_t Z))\) is 1-Lipschitz in \(Z\) since \(\sigma_t/q\le1\). Its variance is at most one by Gaussian Poincare. If the probability of falling below \(-T\) is at most \(1/8\), charge this fraction of the disagreement. Otherwise its mean is at most \(-T+\sqrt8\), so \(\mathbb E[T_t h(X)\mid y]\le1/8\) by Chebyshev for sufficiently large \(T\).

In the latter case take two points \(Y_\pm=y\cos\alpha\pm Z'\sin\alpha\) with a common fresh Gaussian. Each has the conditional law of the end of two successive steps of time \(t\) from \(y\). Both \(h\) values are zero with probability at least \(3/4\). Globally, the probability of a double change \(h(Y_-)\ne h(Y)\ne h(Y_+)\) is exactly \(B(\alpha)/2\), by the triangle identity for three bits. Sum over the two choices of \(h\). The upper extreme is treated by complements. This proves (G4).

The returns are summable. For disjoint intervals of angles up to \(\pi/4\) their total integral of \(B(\alpha)/\alpha\) against \(d\log\alpha\) is at most \(CP\). Indeed put \(F(\alpha)=S_f(\alpha)/\alpha\). The integrand before the measure is \(2(F(\alpha)-F(2\alpha))\ge0\). Integrating from any positive lower cutoff cancels the overlapping intervals, and \(F\le CP\).

\subsection{Comparing the directions}\label{comparing-the-directions}

For vectors \(a,b\) let \(L(a,b)=\min(|a|,|b|)|\widehat a-\widehat b|\), with hats denoting unit directions and the value zero if either vector vanishes. This function is Lipschitz in each argument with absolute constant. Indeed changing a length costs at most twice its change and \(\min(|a|,|a'|)|\widehat a-\widehat a'|\le |a-a'|\). Also

\[ L(a,b)^2\le 2(|a|+|b|)(|a|+|b|-|a+b|).\]

This follows by expanding the difference of squares and using \(\min(|a|,|b|)^2\le |a||b|\).

Write \(A=\nabla u\), \(A^g=\nabla(u\circ g)\), so the rotation of the gradient back into the first coordinate frame is included. Let \(C_t=\{x: |z(x)|\le T+1\}\), and take a smooth nondecreasing cutoff \(H\) of the mean, with \(0\le H'\le1\), \(H'=1\) on \([\Phi(-T),\Phi(T)]\) and \(H'=0\) outside \([\Phi(-T-1),\Phi(T+1)]\). All constants may depend on this fixed choice. Put \(J_g=\int_{C_t\cap g^{-1}C_t} L(A,A^g)\). We claim

\[ \begin{aligned}
 M &\lesssim B(\alpha)+\|H(u)-H(v)\|_1+qJ_g+qP\sqrt{D_t},\\
 \int|\nabla(H(u)-H(v))|
 &\lesssim q^{-1} M+J_g+P D_t,\\
 \int_{C_t}|A-A^h| &\lesssim q^{-1}M_h+P\sqrt{D_t}
                 \qquad\text{for every orthogonal }h .
 \end{aligned}\tag{G5}\]

For the first line remove (G4). On two central points local disagreement is bounded by \(|u-v|\), the angle of the normals times an absolute constant, and the two halfspace errors. Indeed first change the threshold, then rotate the normal in its plane, where a wedge of angular length at most twice the rotation angle accounts for the disagreement on each circle. A dummy coordinate handles dimension one. On this fixed band \(I\) is bounded below, so the normal difference costs at most \(C(qL(A,A^g)+b(x)+b(gx))\). Whenever the means are not both in the same extreme tail, \(|u-v|\le C|H(u)-H(v)|\): a chord with one endpoint in the middle and one in the tail has slope bounded below by compactness and \(H'=1\) at the join. If either point lies outside the enlarged band and the pair remains, the cutoff difference is bounded below by a positive constant. Now use (G3), \(D_t\le1\) and absorb \(M/4\).

For the second line the two gradient lengths, after multiplication by \(q\), are within the respective deficits \(b\) of \(H'(u)I(u)\) and \(H'(v)I(v)\). This scalar profile is Lipschitz on \([0,1]\). The angular term is at most \(qL(A,A^g)\) where both derivatives can be nonzero. Use \(\int|u-v|\le M\).

For the third line compare the two local halfspaces for \(f\) and \(f\circ h\). Their disagreement is at most \(m_h\) plus the two errors. For two thresholds in \([-T-2,T+2]\) this controls the distance of their normals up to a fixed constant. First equalize the thresholds at a cost bounded by the original disagreement. For equal thresholds, on circles of radius at least \(2(T+2)\) the arcs and their complements both have length bounded below in angle. Their symmetric difference has angular length bounded below by a constant times the rotation angle. These radii have positive Gaussian probability. The difference of the two \(I\) values is controlled by the difference of means on that band. If the second threshold is outside this larger interval while the first lies in \(C_t\), the difference of means alone is bounded below. Thus \(q|A-A^h|\) costs at most a constant times \(m_h\), the two errors and the two deficits. Integration proves (G5).

\subsection{Spending perimeter only once}\label{spending-perimeter-only-once}

First consider lengths \(r_i\) small enough to take \(\alpha_i\in[L_0r_i,1.1L_0r_i]\) with \(2\alpha_i\le\pi/2\), where \(L_0\) is a sufficiently large absolute constant. Set \(e^{-2t_i}=\cos\alpha_i\) and \(q_i=\sqrt{e^{2t_i}-1}\asymp\alpha_i\). Take \(g=g_i\) in (G5) at this time. The function \(H(u)-H(v)\) is invariant under \(K\) and odd under \(g_i\). By (G2) and the second line of (G5), its norm in the first line costs at most \(Cr_i(M_i/q_i+J_{g_i}+PD_{t_i})\), where \(M_i=M_{g_i}\). Choose \(L_0\) large enough to absorb the term containing \(M_i\). We get

\[ M_i\lesssim B(\alpha_i)+q_i J_{g_i}+q_i P\sqrt{D_{t_i}}. \tag{G6}\]

Thin the list for the moment so successive lengths have ratio at least \(R\), a large absolute constant chosen last. In that order start with \(f_0=f\) and set \(f_i=(f_{i-1}+f_{i-1}\circ g_i)/2\), renumbering within the list. Write \(d_i=P_{t_i}(f_{i-1})-P_{t_i}(f_i)\). These numbers are nonnegative and \(\sum d_i\le P\) because smoothing time increases. The two gradients before averaging have equal integrated norms, since rotations commute with smoothing and preserve the measure. The squared estimate for \(L\) and Cauchy-Schwarz therefore bound their integrated angular term by \(C\sqrt{P d_i}\).

We need that bound for the original cut. The earlier average is a convex combination of translates by words in the earlier rotations, each letter used at most once. Each word moves \(f\) in \(L_1\) by at most \(\sum_{j<i}M_j\), by telescoping and invariance of measure. The last line of (G5) on \(C_t\) thus bounds the cost of replacing the first gradient. Change variables by \(g_i\) for the second gradient. Since \(L\) is Lipschitz, (G6) gives

\[ \frac{M_i}{r_i}\lesssim
 \frac{B(\alpha_i)}{\alpha_i}+\sqrt{P d_i}
 +P\sqrt{D_{t_i}}+\sum_{j<i}R^{j-i}\frac{M_j}{r_j}. \tag{G7}\]

Take the Euclidean norm in the index. The last convolution has operator norm at most \(1/(R-1)\), so it can be absorbed. Choose angles independently and uniformly in log scale in the indicated intervals and average the squared estimate. The return terms cost \(O(P^2)\) by the return estimate and \(B(\alpha)/\alpha \lesssim P\). The deficits have bounded sum in expectation by (G3), since \(d\log q/d\log\alpha\) is bounded above and below by positive constants on this range and the intervals are disjoint. The perimeter drops telescope for every choice of angles.

Split the initial list into a constant number of residue classes to achieve the required ratio \(R\). The omitted large lengths contribute \(O(P^2)\) by \(M_i\lesssim P\) and geometric summation. This proves (G1).

Only (G2) used the spectral hypothesis. The theorem remains valid if one assumes (G2) directly with a uniform constant. The argument does not require a common eigenbasis, a joint spectral inequality or bounds on the dimensions of the invariant subspaces.

\section{\texorpdfstring{The lower bound for \(L_1\)}{The lower bound for L\_1}}\label{the-lower-bound-for-l_1}

We first treat a nondecreasing subadditive \(\psi\), positive away from zero and zero there. This entails a factor of at most two for every metric-preserving function. Indeed triangles on the line give subadditivity. Isosceles triangles give \(\psi(x)\le2\psi(y)\) for \(0<x\le2y\). Thus the running supremum \(\bar\psi(y)=\sup_{0\le x\le y}\psi(x)\) lies between \(\psi\) and \(2\psi\) and is subadditive by splitting each argument. Passing to the envelope changes each distortion and each profile by at most a factor two.

\textbf{All rows on one quotient.} On the good sign tuples modulo the symmetries, replace \(D\) off the diagonal by

\[                  d_s=s\max(1,\min(D,2^m)).\]

This is a metric since both capping and taking the maximum with a discrete metric preserve the triangle inequality. It is uniformly sketchable. Below the new minimum, compare public hashes for equality. If the far cutoff reaches the diameter bound the far promise is empty. In the remaining cases use the original test after rescaling. For each $0\le a<m$ put $s_a=2^a s$ and $t=2^a/N$. We claim
\[
 c_1(X,\psi\circ d_s)^2\gtrsim
 \sum_{i=a}^m \frac{\psi(2^i s)^2}{2^{i-a}\psi(s_a)^2}. \tag{1}
\]
Only the noise time changes with the row. The space is fixed.

Normalize an embedding to be noncontracting and write \(K_0\) for its distortion. Use the parity representation with \(L=K_0\psi(2^m s)\) and multiply the cut probability law by \(L\). Write \(\int\) for integration against these weights. Extend each lifted cut to all exceptional tuples by its value on one fixed good tuple. This preserves all the required symmetries. For each \(i\) choose a lift of \(g_i\) and let \(R_i\) be its block sign flip. Then

\[ \int\|f-f\circ R_i\|_1\gtrsim \psi(2^i s),\qquad
 \int S_{2t}(f)\lesssim K_0\psi(s_a).\]

Indeed on every good tuple the flip travels at least \(c2^i s\), and subadditivity handles the absolute constant. On a noise pair of good tuples the original distance is at most the total Hamming fraction \(H\) without alignment. Its unconditional expectation is at most \(Nt=2^a\). Use \(\psi(s\max(1,H))\le(1+H/2^a)\psi(s_a)\). Exceptional pairs cost at most \(O(LN/n)\), negligible since \(L\le K_0 2^m\psi(s_a)\). This is why rounding the shortest distances up costs so little. We only need their mean under one experiment.

Transfer to the functions \(u\) above. The additive error
\(O(LN^{-3})\) is absorbed by \(K_0\psi(s_a)\). To keep the
movements while paying for the gradient only near the boundary,
put \(v=3u^2-2u^3\). Write \(M_i=\int\|v-v\circ R_i\|_1\).
We obtain

\[ \psi(2^i s)\lesssim M_i+K_0\psi(s_a),\qquad
 \int\|\nabla v\|_1\lesssim K_0\psi(s_a)/\sqrt t .\]

Indeed \(|v-u|\le u(1-u)\) and
\(|\nabla v|=6u(1-u)|\nabla u|\lesssim u(1-u)/\sqrt t\).
The transferred moment estimate pays for both.

For the Gaussian theorem take the subgroup of block flips in \(\ker Q\). The \(R_i\) normalize it and are involutions. Their lengths can be taken as \(r_i=C_*\sqrt{2^i/N}\) with \(C_*=2/\sqrt{c_0}\) from (L3). Indeed decompose an invariant smooth function into characters under the block sign group. Only characters of \(G\) occur. A component \(v_\chi\) is odd in every block with \(\chi(q_j)=-1\). By Gaussian Poincare conditional on all other blocks its energy is at least their count times \(\|v_\chi\|_2^2\). Energies are orthogonal by invariance of the Dirichlet form. The binary comparison bounds \(4r_i^{-2}[\chi(g_i)=-1]\) by that count.

Apply the Gaussian theorem to $i>a$ and integrate over cuts
using the Euclidean triangle inequality. We get
\[
 \left(\sum_{i=a+1}^m 2^{a-i}M_i^2\right)^{1/2}
  =C_*\sqrt t\left(\sum_{i=a+1}^m M_i^2/r_i^2\right)^{1/2}
 \lesssim K_0\psi(s_a).
\]
The additive errors have weighted norm $O(K_0\psi(s_a))$
by geometric summation. This proves (1) since the diagonal
term is one. Bounded $m$ can use a pair by subadditivity.

\section{Higher exponents on the same quotient}\label{sec:higher}

For $2\le q<\infty$ we need no new space. Fix one good tuple
and take its orbit under the block flips. On this orbit
$D(u,u^g)\asymp d(g,0)$, so distinct points of the orbit
with the capped metric have distances comparable to $sd$
on $G$. We use the upper bound $D(u,u^g)\le d(g,0)$ as well.

Fix a row $0\le a<m$. To see that row take as step $Y$ the
sum of $2^a$ independent uniform generators. Its cost is at
most $2^a$. If $\chi(g_i)=-1$ for $i>a$, then the probability
$\beta$ that one generator is odd for $\chi$ lies between
$c_0 2^{-i}$ and $1/2$ by (L3). Thus
\[
 \Pr[\chi(Y)=-1]=\tfrac12(1-(1-2\beta)^{2^a})
 \gtrsim 2^{a-i}.
\]
Write $\Delta_g h(x)=h(x)-h(x+g)$ and
$E_q(h)=\mathbb E_{x,Y}|\Delta_Y h(x)|^q$ with $x$ uniform.
For real $w$ odd under translation by $g_i$, only characters
odd for $g_i$ occur. Parseval gives
$\|w\|_2^2\lesssim 2^{i-a} E_2(w)$. Apply this to the signed
power $\operatorname{sgn}(w)|w|^{q/2}$. The mean value inequality
and H\"older give
\[
 \|w\|_q^q\lesssim 2^{i-a} q^2 E_q(w)^{2/q}\|w\|_q^{q-2},
 \qquad \|w\|_q\lesssim q\,2^{(i-a)/2} E_q(w)^{1/q}.
\]
Indeed the squared difference of signed powers at $b,c$ is
at most $Cq^2|b-c|^2(|b|^{q-2}+|c|^{q-2})$.
At $q=2$ use Parseval directly.

Integrate the scalar estimate in the target for $L_q$-valued
functions, using $L_q$ norms in the energy. Starting at $h_a=h$,
average $h_{i-1}$ with its translate by $g_i$ to get $h_i$
and put $w_i=h_{i-1}-h_i$. Then $w_i$ is odd under this translation.
The sum of the $q$th powers of the absolute half-sum and
half-difference of two reals is at most the average of their
absolute $q$th powers by the parallelogram law and convexity.
Apply this to each step difference. Translations commute, so
\[
 E_q(h_i)+E_q(w_i)\le E_q(h_{i-1}).
\]
Since $\Delta_{g_i}h_i=0$, we have
$\|\Delta_{g_i}h\|_q\le2\sum_{j=a+1}^i\|w_j\|_q$ on the product
of source and target measures. Divide by $2^{(i-a)/2}$ and sum
in $\ell_q$. The resulting geometric convolution costs a constant.
The telescope bounds the answer by $Cq E_q(h)^{1/q}$.
For a noncontracting embedding of the transformed quotient
with distortion $K_0$ restricted to this orbit, we conclude
\[
 \left(\sum_{i=a+1}^m
 [2^{-(i-a)/2}\psi(2^i s)]^q\right)^{1/q}
 \lesssim q E_q(h)^{1/q}\le q K_0\psi(2^a s).
\]
The diagonal term in every normalized row is one.

\section{Matching the sum for every transformation}\label{matching-the-sum-for-every-transformation}

We prove the interval theorem. Work first with nondecreasing subadditive \(\psi\) by the envelope argument above. At each \(s_i=2^is\), \(0\le i\le m\), the scale map gives a Hilbert map \(V_i\) whose distances are at least a fixed positive constant when \(d\ge s_i\), and at most \(C\min(1,\sqrt{d/s_i})\) everywhere. The constants depend only on \(A,B\). Each map may be centered at a fixed point. The construction above uses scale \(s_i/(12A)\).

Set \(b=\max(2,q)\) and take weights \(w_i^b=\psi(s_i)^b-\psi(s_{i-1})^b\), starting at \(w_0^b=\psi(s)^b\). For \(q\le2\) combine \(w_i V_i\) orthogonally, then embed Hilbert space into \(L_q\) by Gaussian projections normalized by the \(q\) norm of a scalar standard normal. For \(q>2\) project each Hilbert map this way first and take disjoint supports. In both cases the \(b\)th power of the new distance is the sum of the \(b\)th powers of the weighted Hilbert distances.

If \(s_j\le d(x,y)<2s_j\), the contributions through \(j\) lie between constant multiples of \(\psi(s_j)^b\), which by subadditivity lies between \(2^{-b}\psi(d(x,y))^b\) and \(\psi(d(x,y))^b\). The remaining terms have sum at most

\[                   C^b\sum_{i>j}\psi(s_i)^b 2^{-(i-j)b/2}.\]

This proves the upper bound. Using increments of the transformed distance is important for functions that barely grow at small scales.

For \(1\le q\le2\), every finite configuration in \(L_q\) embeds isometrically in \(L_1\). Here is one justification. The endpoints use identity or Gaussian projection. For \(1<q<2\) on the real span of the configuration, \(e^{-\|x-y\|_q^q}\) is positive definite. Indeed scalar \(|a-b|^q\) is squared Hilbert distance by integrating \(1-\cos(t(a-b))\) against a constant times \(t^{-1-q}dt\) on the positive half-line, and one can integrate over the target measure. Use the exponential Gram series. By Bochner\textquotesingle s theorem there is a random linear functional \(Z\) with this characteristic function. Then \(\mathbb E |Z(x)|=c_q'\|x\|_q\) by the same cosine integral at exponent one and Tonelli, since \(\int_0^\infty(1-e^{-t^q})t^{-2}dt\) is finite and positive. Thus the lifted example supplies all lower bounds in this range.

The same quotient witnesses every row for both ranges of $q$.
This proves the simultaneous lower bound.

\section{Exactly which functions work without a scale restriction?}\label{exactly-which-functions-work-without-a-scale-restriction}

For any fixed \(1\le q<\infty\), a metric-preserving \(\psi\) gives uniformly bounded \(L_q\) distortion on every uniformly sketchable family if and only if for some \(C<\infty\) and \(\eta>0\),

\[ \frac{\psi(y)}{\psi(x)}
 \le C(y/x)^{1/2-\eta}\qquad(0<x\le y).\]

Sufficiency follows by summing the geometric series. Conversely suppose all interval bounds are at most \(L\). Fix a starting scale, put \(a_i=2^{-i/2}\psi(2^i s)\) and \(U_j=\sum_{i\ge j}a_i^b\). Then \(U_j\le L^b a_j^b\) by the bound on every shifted row. Hence \(U_{j+1}\le(1-L^{-b})U_j\), giving the strict power saving on dyadic ratios. An isosceles triangle handles intermediate ratios. In particular the class of admissible transforms is independent of the finite target exponent.

The upper implication even holds on arbitrary metric spaces when the protocol bounds hold on all finite subspaces with identical parameters. For each dyadic scale on the whole space take an anchored Hilbert map satisfying the scale inequalities. It exists by compactness of bounded Gram entries, since positive semidefiniteness and all constraints on squared distances are closed finite tests. Sum over all integer scales as before. At the small end the limit \(\psi(0+)\) of the monotone envelope may be positive. Add an equilateral Hilbert coordinate of this length so the lower telescoping sum is unchanged. The estimates prove convergence pointwise after anchoring. Gaussian projections on arbitrary Hilbert spaces use independent normals on an orthonormal basis and convergence in \(L_q\) on each countable support.

\subsection{One space tests every transformation}\label{one-space-tests-every-transformation}

There is a countable sketchable metric \(U\) with finite bounded balls such that, simultaneously for every metric-preserving \(\psi\) and \(1\le q<\infty\),

\[ c_q(U,\psi\circ d_U)\asymp_q
 \sup_{s>0,\,m\ge0}\mathcal C_{\max(2,q)}(\psi;s,m),\]

allowing infinity. In particular every transformation that works on this single space works on all uniformly sketchable families.

Take the interval witnesses for \([2^{-k},2^k]\), \(k=1,2,\ldots\). Give component \(k\) radius label \(2^k\) and put the distance between distinct components equal to the larger label. The label dominates the component diameter, so the triangle inequality holds. Every bounded ball meets finitely many finite components. At threshold \(r\) identify all components with labels at most \(r\) by one common symbol, since all their pairs are near. For the rest compare component indices by public hashing and use the component protocol with error reduced to $1/6$. For the given public seed, append the component decoder table to each message. Its size is constant since the message alphabets are fixed. Hash collisions between distinct components cost at most another $1/6$. The symbol is kept separate from all hash values. On different symbols answer far, which is correct on the promise. Thus the sketch budgets remain absolute.

The upper estimate follows from the whole-space construction. For the lower estimate any finite row with dyadic starting scale occurs in a component. Rounding an arbitrary starting scale up to a power of two changes each transformed value by at most a factor two in either direction by the isosceles test.

There is even a \textbf{compact} space which detects the qualitative criterion restricted to \(0<x\le y\le1\). Use the same union with intervals \([2^{-2k},2^{-k}]\), labels \(2^{-k}\) and one limit point of label zero. All but finitely many components lie in any given neighborhood of this point. The sketch works unchanged. If the distortion is bounded then every row in these windows has norm at most some \(L\). By the tail argument on a finite row, the normalized ratio after \(h\) doublings is at most \(L(1-L^{-b})^{h/b}\) whenever those doublings lie in a window. Fix \(h\) so this is at most \(1/2\). Every start \(2^{-n}\) with \(n\ge 2h+2\) allows these \(h\) doublings in the window \(k=\lceil n/2\rceil\). Iterate until fewer than \(h\) steps remain or the starting exponent falls below \(2h+2\). The remaining bounded number of doublings costs a fixed factor by subadditivity. This proves a strict power saving on the unit interval. Conversely that saving suffices by the upper construction using only scales at most one.

\subsection{Powers and the endpoint}\label{powers-and-the-endpoint}

For \(\psi(x)=x^p\), \(0<p\le1\), the entire profile reduces to

\[                   \left(\sum_{i=0}^m 2^{ib(p-1/2)}\right)^{1/b}.\]

Thus at fixed sufficiently large sketch budgets, for aspect ratio at most \(\Phi\ge2\) and \(0<p\le1/2\) the worst distortion is

\[       \asymp_q \min\{\log(2\Phi),1/(1-2p)\}^{1/b},\]

omitting the reciprocal at equality. For fixed \(p>1/2\) it is of order \(\Phi^{p-1/2}\). The upper and lower bounds for the sum are uniform through the transition. With unlimited aspect ratio the admissible powers are exactly \(0<p<1/2\). This answers Khot and Naor\textquotesingle s Question 3 in the sense of their Fact 6: their finite \(\ell_{1-\varepsilon}\) formulation works for \(1/2<\varepsilon<1\) and fails at equality. More precisely, on finite inputs the least quasi-norm distortion into \(\ell_p\) is \(c_1(X,d^p)^{1/p}\) for \(0<p\le1\). One direction raises each coordinate difference to power \(p\), an \(L_1\) distance by the parity integral of \(1-e^{-tr}\) against \(t^{-1-p}dt\) for \(p<1\). For the other direction write the finite \(L_1\) distance as weighted cuts and take the \(p\)th root of each weight as its coordinate amplitude. Thus at \(p=1/2\) the sharp worst quasi-norm distortion is of order \(\log\Phi\) for \(\Phi\ge2\).

\section{From Hilbert thresholds to one map on a group}\label{sec:thresholds}

The same perimeter inequality answers a second question. Here
the metric itself admits Hilbert threshold maps. The communication
hypothesis earlier gave these maps for its square root. Thus this
section's upper bounds apply also to square roots of sketchable
group metrics. The reverse transfer of examples would require
squaring a metric, which can destroy the triangle inequality.

Following Ding, Lee and Peres~\cite{dlp}, say that $D$ has Hilbert
threshold constant at most $K$ if for each $R>0$ a 1-Lipschitz map
to Hilbert space separates every pair at distance at least $R$
by at least $R/K$. Their Lemma~5.2 embeds smaller powers.
How much does one map into $L_1$ cost at the original exponent?

\begin{statementblock}{Theorem}{phase}{The cost of assembling thresholds}
Fix a sufficiently large absolute $K$. On finite groups with
element orders at most $E\ge2$, take bi-invariant metrics $D$
with Hilbert threshold constant at most $K$ and nonzero
distances in $[s,2^m s]$.
For every metric-preserving $\psi$ and $1\le q<\infty$, put
$b=\max(2,q)$. The supremum of $c_q(\psi\circ D)$ has order
\[
 \min\left\{
 \max_{0\le j\le m}
 \left(\sum_{i=j}^m
 \left[\frac{\psi(s_i)}{2^{i-j}\psi(s_j)}\right]^b\right)^{1/b},
 \ \sqrt{1+\log E+\frac1{(2-q)_+}}\right\}.
 \tag{T1}
\]
The second term is infinite for $q\ge2$. Constants may depend
on $K$ and, only above two, on $q$. For fixed $s,m,E$ one
abelian $2$-group with one metric witnesses all the lower
bounds simultaneously. Its exponent is at most $E$.
\end{statementblock}

For $\psi(t)=t^p$, $0<p\le1$, the order is
\[
 \left(1+\min\{m,(1-p)^{-1},\log E+(2-q)_+^{-1}\}\right)^{1/b},
\]
with the same convention at zero denominators. In particular,
for the original distance the worst loss into $L_1$ grows as
$\sqrt{\log E}$ without an aspect restriction. Into $L_2$
the loss can grow without bound even for $E=2$.

\subsection{Sample one map at each resolution}

Pass to the nondecreasing envelope as before. At scale $R=s_i$
there is a random map $V_i$ into a Hilbert unit sphere such
that, writing $Z_i=\|V_i(x)-V_i(y)\|$ and $d=D(x,y)$, we have
\[
 \mathbb E Z_i^2\lesssim\min(1,d^2/R^2),
 \qquad \mathbb E Z_i^2\gtrsim_K 1\quad(d\ge R).
 \tag{T2}
\]
In addition, every nonzero $Z_i$ is at least $c/E$. For abelian
groups take $V_i$ to be a character $\chi_i$. Indeed average
$\exp(-\|f(x)-f(y)\|^2/R^2)$ for the threshold map $f$ over
translations. The result is a positive semidefinite kernel of
diagonal one depending only on the difference. Its Fourier
coefficients are probabilities and every nontrivial chord
between roots of unity in the character image has length at
least $4/E$. We prove the general case below.

The first bound in (T1) requires no group structure at all.
Use the threshold kernel directly for a deterministic Hilbert
map, so its squared distances are twice one minus that kernel.
Repeat the weighted construction of
Section~\ref{matching-the-sum-for-every-transformation}
with the improved movement bound $\min(2,Cd/R)$.

Now let $1\le q<2$.
Put $w_i^2=\psi(s_i)^2-\psi(s_{i-1})^2$ with initial weight
$w_0=\psi(s)$. For each outcome use the Hilbert vector
$(w_iV_i(x))_{i=0}^m$, taking the $L_q$ norm over the
outcomes. This gives a real $L_q$ map by Gaussian projection.
For $s_j\le d<2s_j$, the squared distance through $j$ is at most
$4\psi(s_j)^2$ and has expectation at least $c_K\psi(s_j)^2$.
Thus even the first moment of distance is at least
$c'_K\psi(s_j)$.

Let $u=2-q>0$ and $a=\lceil\log_2 E\rceil$.
Scales $j<i\le j+a$ cost $O(a\psi(s_j)^2)$ in mean square
by subadditivity. On the remaining scales every nonzero $Z_i$
is at least $c/E$. Hence the $q$th moment of the Euclidean
tail is bounded by
\[
 \sum_{i>j+a} w_i^q\,\mathbb E Z_i^q
 \lesssim \psi(s_j)^q\sum_{k>a} E^u2^{-ku}
 \lesssim \psi(s_j)^q/u .
\]
Replacing the random movements by deterministic Hilbert lengths
would lose the saving on rare events. Finally
$u^{-1/q}\lesssim u^{-1/2}$ uniformly since
$u\log(1/u)$ is bounded.

\subsection{Why sampling still works without commutativity}

The normalized Hilbert--Schmidt distance from a unitary $U$
to the identity on an $n$-dimensional space is
\[
 \lambda(U)=\|U-I\|_{\mathrm{HS}}/\sqrt n.
\]
It is conjugation invariant and subadditive under products.
Sampling a whole irreducible representation can give arbitrarily
small nonzero movements. We will sample a block instead.

Call a unitary action primitive if it is irreducible and has
no orthogonal decomposition into several nonzero subspaces
permuted by the action. We first show that in a finite primitive
unitary group $P$ with element orders at most $E$,
\[
              \lambda(U)\gtrsim 1/E \qquad(I\ne U\in P).
              \tag{T2a}
\]
For a nonabelian finite simple group $S$ with the same order
bound this estimate holds in every nontrivial irreducible
representation. Outside the alternating family, the classification
of finite simple groups and the character ratio bound
of Duyan, Halasi and Podoski~\cite[Theorem~3.1]{dhp}
give $|\operatorname{tr}U|/n\le19/20$ at every nonidentity
element. This is the only use of classification.

For $S=A_l$, $l\ge5$, any nonidentity element fails to commute
with some three-cycle. The resulting commutator is supported
on at most six points. Inside an alternating group on five or
six points containing its support, its conjugates and their
inverses generate by simplicity. Thus a three-cycle is a product
of a bounded number of them. All three-cycles are conjugate,
and any even permutation is a product of at most $l$ of them
by pairing transpositions. Since the mean squared $\lambda$
in a nontrivial irreducible representation is two, subadditivity
gives $\lambda(U)\gtrsim1/l$. An odd length cycle shows $l-1\le E$.

Return to $P$. Its center $Z$ consists of scalars. Any abelian
normal subgroup is scalar since the action permutes its joint
eigenspaces. Let $P_0$ be generated by the elements with
$\lambda(U)<c/E$, for a sufficiently small absolute $c$.
It is normal. If $P_0 Z\ne Z$, choose a minimal nontrivial
normal subgroup $N/Z$ of $P/Z$ inside $P_0 Z/Z$.
The center of $N$ is $Z$ by the preceding observation.
We claim that every $h\in N\setminus Z$ has
$\lambda(h)\gtrsim1/E$.

If $N/Z$ is abelian, some conjugation in $N$ multiplies $h$
by a scalar other than one, forcing trace zero. Otherwise
$N/Z$ is a direct product of nonabelian simple groups. Indeed
the $P/Z$-conjugates of a minimal nontrivial normal subgroup
of $N/Z$ generate it and distinct conjugates commute. They
cannot be abelian, so each has trivial center by minimality.
The product is direct and any normal subgroup of one factor
is now normal in $N/Z$.

Choose a factor $S$ on which $h$ projects nontrivially and
let $H$ be its preimage in $N$. Choose $k\in H$ so that
$[h,k]$ has nonidentity image in $S$. We estimate this
commutator through conjugation on the space of all $n$ by $n$
matrices. Since scalars act trivially this is an ordinary
representation of $S$ on restriction to $H$.

At least three quarters of its dimension lies in nontrivial
representations. To see this, the original representation
restricted to $N$ is a sum of copies of one irreducible type,
since $P$ permutes the isotypic subspaces. The derived subgroup
of $H$ is normal in $N$ and maps onto $S$. Its fixed space
must therefore be zero, as on each copy it is either zero or
everything, with the same choice on all copies. Thus the
irreducible $H$-summands all have dimension at least two.
If the multiplicities are $m_j$, the dimension of the
commutant is $\sum m_j^2\le(n/2)^2$ by Schur's lemma.
This proves the assertion.

The simple group estimate now gives a lower bound $c'/E$
for the normalized movement of conjugation by $[h,k]$.
But conjugation by $U$ has movement at most $2\lambda(U)$
by its tensor description $U\otimes\overline U$. Also
$\lambda([h,k])\le2\lambda(h)$. This proves the claim.
The order bound applies to all the sections used here since
orders can only decrease in quotients.

For each small generator $U$ of $P_0$ and $h\in N$, the
commutator belongs to $N$ with movement at most $2c/E$.
It must be scalar. As $U$ has nonzero trace, the scalar is
one. Thus $P_0 Z$ centralizes $N$, contradicting
$Z\ne N\subseteq P_0 Z$. We conclude $P_0\subseteq Z$.
The scalar chord bound proves (T2a).

Finally average the threshold kernel under both translations.
The resulting Gram matrix gives unit vectors indexed by the
group. Left translation acts unitarily, so write these vectors
as $\pi(x)v$. Right invariance allows us to average their squared
distance over conjugates of $x^{-1}y$. On each irreducible
summand this replaces the rank-one matrix of the component of
$v$ by a scalar matrix of the same trace. Thus we may sample
one irreducible summand with probability the squared norm of
that component and use the normalized Hilbert--Schmidt
distances between the corresponding matrices.

In that summand choose a permuted orthogonal decomposition
into as many blocks as possible. Irreducibility makes the
action transitive on the blocks. Each stabilizer acts primitively
on its block, since any refinement could be transported to all
the blocks. Choose one block $W$ uniformly. Use as $V_i(x)$
the restriction of $\pi(x)$ to $W$, divided by
$\sqrt{\dim W}$ in Hilbert--Schmidt norm. The expected squared
distances are unchanged. Different image blocks give distance
$\sqrt2$, and for a common image (T2a) applies to the relative
action on $W$. This proves the promised separation in (T2).

\subsection{What one binary group detects}

For $m=0$ take two points. Otherwise use the binary group of
Section~\ref{sec:layers} with levels zero through $2m$ and metric $s\sqrt d$.
The protocol construction supplies an absolute Hilbert threshold
constant. For any row starting at $j$ take as step $Y$ the
sum of $4^j$ independent uniform generators. Its length is at
most $s_j$. For $\chi(g_{2i})=-1$ with $i>j$ the same calculation
as in Section~\ref{sec:higher} gives
$\Pr[\chi(Y)=-1]\gtrsim4^{j-i}$. For $q\ge2$ apply that section's
averaging argument to $g_{2i}$ for $i>j$, replacing the length
factors $2^{(i-j)/2}$ by $2^{i-j}$. The geometric convolution
still has bounded norm. Since the lengths of these elements are
comparable to $s_i$, this gives the entire first bound in (T1)
from below.

For $1\le q<2$, summing from the first index detected by a
character gives
\[
 \sum_{i>j}4^{j-i}[\chi(g_{2i})=-1]\lesssim \Pr[\chi(Y)=-1].
\]
For a noncontracting embedding into $L_q$ of distortion $C$
the $q$th powers of its distances are squared Hilbert distances.
After averaging over translations these are nonnegative sums
of character disagreements. Thus
\[
 \sum_{i>j}4^{j-i}\psi(s_i)^q\lesssim C^q\psi(s_j)^q .
\]

Let $L$ be the square of the first expression in (T1).
In a maximizing row starting at $j$ write
$a_k=2^{-k}\psi(s_{j+k})/\psi(s_j)$. Each entry is at most
one. Restarting at $j+k$ gives
\[
 L-k\le\sum_{l\ge k}a_l^2\le L a_k^2 .
\]
Thus on the first $\lfloor L/2\rfloor$ doublings, when $L\ge2$,
the transform is comparable to a linear function with a single
slope. Substituting in the preceding bound and including the
diagonal term gives
$C^q\gtrsim\sum_{k=0}^{\lfloor L/2\rfloor}2^{-k(2-q)}$,
hence $C\gtrsim\sqrt{\min\{L,1/(2-q)\}}$. Bounded $L$ needs
only $C\ge1$. We still need the $\log E$ term.

\subsection{Filling the gaps between binary points}

For an integer $w\ge1$ take the same binary construction with
last level $h=2w$ and no rescaling. It has $N=256\cdot4^h$ generators
$q_j$. Write $Qb=\sum b_jq_j$.
Take the flat torus $\mathcal T=\mathbb R^N/\Lambda$ with
$\Lambda=\{b\in\mathbb Z^N:Qb=0\}$. Equip it with the
translation-invariant metric
\[
 D(x,0)=\inf_{b\in\mathbb Z^N}
 \left\{|x-b|_2+\sqrt{d(Qb,0)}\right\}.
 \tag{T3}
\]
Thus one can walk in Euclidean space or take an integer shortcut.
The infimum is attained. Concatenation proves subadditivity and
the zero set is exactly $\Lambda$. For integer $z$ one has
$D(z,0)=\sqrt{d(Qz,0)}$, since $d(Q(z-b),0)$ is at most
the number of odd coordinates of $z-b$, hence at most $|z-b|_2^2$.
We use Haar probability. The underlying torus is flat, but (T3)
with its shortcuts need not be its geodesic metric.

For clarity we verify the threshold property on the whole space.
Use the coordinate circles $x_j\mapsto e^{2\pi\mathrm i x_j}$
in a Euclidean sum. They measure the distance to the nearest
integer vector up to absolute constants and are Lipschitz for
$D$. At scale $R$, take (T2) on the binary group with metric
$\sqrt d$ at scale $R/2$. Set
$S_\chi=\{j:\chi(q_j)=-1\}$. A second map has coordinates
\[
 R\exp\left(\pi\mathrm i\sum_{j\in S_\chi}\epsilon_j x_j\right)
 \quad\text{in } L_2(\chi,\epsilon),
\]
where $\epsilon_j$ are independent fair signs. It descends to
the torus because its phase on $b\in\mathbb Z^N$ equals $\chi(Qb)$.
Its movement under integer translation by $b$ is at most
$C\sqrt{d(Qb,0)}$ and is at least $cR$ when this distance
is at least $R/2$. Its squared movement under a real increment
$u$ is at most
\[
 \pi^2 R^2\sum_j u_j^2\Pr(j\in S_\chi)\lesssim |u|_2^2
\]
by independence and (T2) on each generator. This proves the
Lipschitz bound by (T3). If $D(x,0)\ge R$, choose the nearest
integer vector $b$. Either the circles already give a small
fixed multiple of $R$, or $|x-b|_2$ is so small compared with
$R$ that the second map retains half its lower bound at $b$.
Both maps measure differences independently of the starting point.

\subsection{The square sum for periodic functions}

For $Qz_i=g_i$, $z_i\in\mathbb Z^N$, translation by $z_i$
is an involution on $\mathcal T$. We claim that for smooth
real $f$,
\[
 \left(\sum_{i=1}^h 2^{-i}\|f(\cdot+z_i)-f\|_1^2\right)^{1/2}
 \lesssim N^{-1/2}\int_{\mathcal T}|\nabla f|.
 \tag{T4}
\]
Indeed the translations by integer vectors form the binary
group. On its character component $\chi$, the function is
antiperiodic in each coordinate $j\in S_\chi$ with shift one.
Its energy in that coordinate is at least $\pi^2$ times its
squared norm by Fourier series on a circle of length two.
The components are orthogonal also in energy. Thus (L3)
gives the spectral hypotheses of (G1) for
$r_i=C_*\sqrt{2^i/N}$.

Here are the changes giving (G1) on the torus. Work on periodic
lifts with Haar centers and $T_t f(x)=\mathbb E f(x+\sqrt{2t}Z)$
for standard Gaussian $Z$. The local cuts are still functions
of an ordinary Gaussian vector. Replace $q$ in the local
halfspace argument by $\sqrt{2t}$, so $dq/dt=1/q$.
Gradient commutation now has factor one. In (G3) integration
by parts has generator $\Delta$ and the factor $e^{-2t}$ in
the negative derivative becomes one. The same deficit bound
and the same regularization follow.

Set $S_f(\alpha)=\mathbb E|f(Y+\alpha Z)-f(Y)|$ for uniform
$Y$ independent of $Z$. Integrating on a straight line gives
the same perimeter bound for every $\alpha>0$. To obtain (G2)
for all $r$, smooth at time $r^2$ and apply the one-gap argument
directly. For the return term take $\alpha=2\sqrt t$ and
$Y_\pm=Y\pm\alpha Z$. The two marginals given $Y$ are the laws
after two steps, and the end-to-end movement averages to
$S_f(2\alpha)$ by translation invariance conditional on $Z$.
In the extreme-center test the conditional score as a function
of the Gaussian increment has Lipschitz constant at most one.
The comparisons of local halfspaces use only the common noise
variable and are unchanged for translations. All lengths can
now be used with no upper cutoff on $\alpha$. The perimeter
drops telescope because heat contracts integrated gradient,
and $d\log q=d\log\alpha$. This proves (T4).

\subsection{One grid tests all the rows in a window}

Use the image of $N^{-1/2}\mathbb Z^N$ in $\mathcal T$.
Its exponent divides $2\sqrt N=2^{2w+5}$. For a window of
$w$ doublings starting at $s_p$, replace $D$ off the diagonal by
\[
       D_p=s_p\max(1,\min(D,2^w)).
\]
The absolute threshold constant survives. For $1<R\le2^w$
use the threshold kernel at $R$ multiplied in length by $R$
before rescaling. The distances are then bounded by $2R$ and
by a constant times $D$. At or below the minimum use an
equilateral map, and above the maximum the separation condition
is empty.

Take a noncontracting embedding of $\psi\circ D_p$ in $L_1$
with distortion $C$. Fix $0\le a<w$. We claim
\[
 C^2\gtrsim\sum_{i=a}^w
   \left(\frac{\psi(s_{p+i})}{2^{i-a}\psi(s_{p+a})}\right)^2 .
 \tag{T5}
\]
Taking gradients at the mesh size could charge an arbitrarily
large slope at the bottom of the window. Instead we smooth each
cut just far enough to see the beginning of this row.

Decompose the embedding distance into weighted cuts. Extend
each cut $f$ to the torus by nearest grid rounding. This moves
points by at most $1/2$ in Euclidean length and commutes almost
everywhere with integer shifts. Write $\sum_f'$ for weighted
summation. Let $\sigma=2^a/\sqrt N$ and put
$u_f(x)=\mathbb E f(x+\sigma Z)$ for standard Gaussian $Z$.
Then
\[
 \sum_f'\|f-u_f\|_1\lesssim C\psi(s_{p+a}).
\]
Indeed the two rounded points have distance at most
$s_p(1+\sigma|Z|_2)$ and $\mathbb E|Z|_2\le\sqrt N$.
Use subadditivity at $s_{p+a}$ and integrate over Haar centers.

To obtain small perimeter flatten the smooth cut near its two
endpoints. Set $v_f=3u_f^2-2u_f^3$. Since
$u_f(1-u_f)\le |u_f-f|$ and $|\nabla u_f|\lesssim1/\sigma$,
\[
 \sum_f'\left(\|v_f-f\|_1+
      \sigma\int_{\mathcal T}|\nabla v_f|\right)
       \lesssim C\psi(s_{p+a}).
\]
For $a<i\le w$ put
$M_i=\sum_f'\|v_f(\cdot+z_{2i})-v_f\|_1$.
The original cuts have total movement at least
$c\psi(s_{p+i})$ because the shift has length comparable to
$s_{p+i}$. Thus $\psi(s_{p+i})\lesssim M_i+C\psi(s_{p+a})$.
On the other hand (T4) and the Euclidean triangle inequality give
\[
 \left(\sum_{i=a+1}^w4^{a-i}M_i^2\right)^{1/2}
 \lesssim \sigma\sum_f'\int_{\mathcal T}|\nabla v_f|
 \lesssim C\psi(s_{p+a}).
\]
The additive error also sums geometrically. Including the
diagonal proves (T5), which transfers to every $1\le q\le2$
by the finite isometry into $L_1$.

\subsection{One group for all the windows}

If $E\ge128$, split the $m$ successive doublings into consecutive
windows of width $W=\lfloor(\log_2 E-5)/2\rfloor$, shortening
the last as necessary. Take the direct product of the grids
above, with the maximum metric. Since every exponent is a power
of two, the product exponent is at most $E$.

An arbitrary maximum of threshold metrics could cost a factor
depending on the number of factors. Here at a threshold $R$,
ignore windows whose upper endpoint is below $R$. Use an
equilateral map of distance $R$ on the joint projection onto
all windows whose lower endpoint is at least $R$. This map is
1-Lipschitz. At most one window remains, and its threshold
map in an orthogonal summand suffices. Divide by $\sqrt2$.
Finally include the binary example on the whole interval as
one more factor, again taking the maximum and combining two
maps orthogonally. For $E<128$ use just that example.

In the nearly linear interval of $\lfloor L/2\rfloor$ doublings
some window contains at least half of
$\min(W,\lfloor L/2\rfloor)$ consecutive doublings. Indeed take
the first such minimum number of doublings, which meet at most
two windows. Apply (T5) from the start of the longer piece.
This gives $C\gtrsim\sqrt{\min(L,\log E)}$ for $q<2$,
using $C\ge1$ in the bounded cases. Combined with the binary
lower bound this proves (T1). Only the choice of which factor
and which row to test used the transformation or the exponent.

\section{When large element orders cost nothing}\label{sec:simple}

An alternating group has long cycles. Its irreducible
representations can have very short nonzero movements.
Nevertheless these movements can be measured by sampling
individual letters of the permutation.

\begin{statementblock}{Theorem}{simple}{Simple factors}
Let $S$ be a finite direct product of nonabelian finite simple
groups. Let $S$ be normal in a finite group $G$. The upper
bound in (T1) holds on $G$ if every element of $G/S$ has order
at most $E$, with no order bound on $S$. The metric need only
be bi-invariant with the stated threshold and interval bounds.

In particular, at bounded Hilbert threshold constant, the
original distances on $S$ embed with bounded distortion in
each fixed $L_q$ for $1\le q<2$. For a single simple factor
this holds even at two. On every fixed product of $r$ such factors, for each
fixed $2\le q<\infty$ the worst distortion into $L_q$ satisfies
\[
        \sup c_q(D)\asymp_{K,q}(\log r)^{1/q}
\]
for large $r$ and sufficiently large fixed $K$. The supremum
is over metrics on that product. A single metric witnesses
all the lower bounds simultaneously.
\end{statementblock}

\subsection{How a character measures support}

Let $\pi$ be a nontrivial irreducible representation of $A_l$,
$l\ge5$. For a permutation $g$ write $s(g)$ for its number of
moved letters and $z(g)$ for its normalized trace under $\pi$.
Put $\delta=\lambda(\pi((123)))^2$. We claim
\[
  1-|z(g)|\asymp 1-\Re z(g)\asymp\min(1,\delta s(g)).
  \tag{T6}
\]
Indeed a three-cycle moves a fraction $\delta/3$ of the
dimension, counting eigenvalues other than one. Normalized
rank of the difference from identity is subadditive under
products. Decompose $g$ into at most $s(g)$ three-cycles
to get the upper bound.

For the lower bound put
$a(g)=\min_{|u|=1}\lambda(u\pi(g))=\sqrt{2-2|z(g)|}$.
Every commutator with $g$ has $\lambda$ at most $2a(g)$,
since scalar phases cancel. The commutator with a three-cycle
used in Section~\ref{sec:thresholds} therefore gives
$\delta\lesssim a(g)^2$ for $g\ne1$. This suffices for bounded
support or $\delta$ bounded below.

Take $s=s(g)\ge100$ and an even integer $t$ in $[s/10,s/8]$.
We can choose $2t$ moved letters disjoint from their images by
taking independent sets in the cycles, of total size at least
$s/3$. Commuting $g$ with $t$ disjoint transpositions on
these letters yields $2t$ disjoint transpositions. Every
element of this cycle type is conjugate to it in $A_l$ as its
centralizer contains an odd permutation.

Every even permutation supported on at most $t$ letters is a
product of four elements of this type. Express each cycle as
a product of two reflections, giving two involutions of the
same parity on the support. If odd, append the same disjoint
transposition to both. Split each resulting involution into
two equal numbers of transpositions and pad the two halves
with the same fresh disjoint transpositions to reach $2t$
in each half. There is room since $l\ge8t$. The padding cancels.
The normalized movement of any such permutation is thus at most
$8a(g)$.

Take the product of $\lfloor t/3\rfloor$ independent uniform
three-cycles. Its support is at most $t$. By Schur's lemma
each matrix has mean $(1-\delta/2)I$, since a three-cycle is
conjugate to its inverse. The expected squared $\lambda$ of
the product is
$2(1-(1-\delta/2)^{\lfloor t/3\rfloor})\gtrsim\min(1,t\delta)$
for $\delta\le1$. This proves (T6).

\subsection{When the simple factors can be permuted}

We prove (T2) with a gap $c/E$ when $S$ is normal in $G$
and the order bound applies only to $G/S$. We allow absolute
factors in both moment estimates. The deterministic Hilbert
maps used at and above two are unchanged.

First allow an irreducible action of $A_l$, $l\ge7$, to
extend to the symmetric group when its type is invariant
under odd conjugation. A unitary intertwiner for a transposition
has scalar square by Schur's lemma. Normalize the square to one
and choose the sign giving nonnegative normalized trace $\tau$.
This gives an ordinary representation, since the transposition
splits the extension by $A_l$. For independent uniform
transpositions $r,t$, Schur's lemma and the even rank estimate
give
\[
        2(1-\tau^2)=\mathbb E\lambda(\pi(rt))^2\lesssim\delta .
\]
Hence the normalized rank loss of one transposition is
$(1-\tau)/2\lesssim\delta$. Multiply any odd permutation
by a transposition and use the even estimate to get rank
loss $O(\delta s(g))$. The lower proof of (T6) applies
unchanged. The commutators there are even for either parity.

Now sample an irreducible representation of $G$ as in (T2).
On restriction to $S$ group equivalent summands into
isotypic spaces. Choose one such space $W$ with probability
proportional to its dimension. Restricting the matrices to
$W$ and normalizing by $\sqrt{\dim W}$ preserves the expected
squared distances. Distinct images of $W$ are orthogonal.
Its stabilizer $H$ contains $S$. On $W$ the action of $S$
is a tensor product of its active irreducible factors and
an identity on a multiplicity space. Here active means
nontrivial. Conjugation by $H$ permutes the active factors,
since the simple factors are the minimal nontrivial normal
subgroups of $S$.

Let $H_0\le H$ fix each active factor setwise and act by
the identity automorphism on every active factor other than
$A_l$ with $l\ge7$. Outside $H_0$ the normalized movement
on $W$ is bounded below by an absolute constant. Indeed if
a factor moves, choose an element in it with absolute
normalized trace at most $1/2$ by character orthogonality.
Its commutator with the moving element acts in two different
tensor factors, so has absolute normalized trace at most
$1/2$. For a nontrivial automorphism on one of the factors
required to be fixed pointwise, take a nonidentity commutator
there. Use the character bound above, or (T6) for the two
small alternating groups. In both cases the commutator costs
at most twice the original movement.

Every automorphism of $A_l$, $l\ge7$, comes from a permutation.
Here is a quick verification. Among elements of order three,
single three-cycles have largest centralizer, by comparing
$3^k k!(l-3k)!/2$ for $k$ disjoint cycles. Thus automorphisms
permute the cyclic subgroups corresponding to triples.
Distinct triples commute as subgroups exactly when disjoint.
The number of common disjoint triples distinguishes intersection
two from intersection one. The largest families with pairwise
intersection two consist of the triples through a pair. Indeed
any other such family is confined to a four-set, as seen by
fixing two triples. Thus pairs are permuted preserving
intersection. The largest intersecting families of pairs
are the stars, recovering the letters. Equivariance of the
action on triples gives the assertion.

Consequently on $H_0$ the active alternating factors of
degree at least seven have permutation actions by conjugation.
Each image contains the alternating group, and the irreducible
type on that factor is invariant because $W$ is preserved.
Use the ordinary lifts above and tensor them to get $V$.
On remaining factors take the identity. Removing these
intertwiners leaves an operator commuting with $S$, so the
action on $W$ is $V\otimes U$ with $U$ an ordinary representation
on the multiplicity space. Crucially $U$ kills $H_0\cap S$.
Indeed the other active factors of an element of that
intersection are central in their simple groups, hence trivial.
Thus $U$ factors through a subgroup of $G/S$.

For $g\in H_0$ let $b(g)$ sum $\delta s$ over the permutation
actions in $V$. Multiplying absolute traces in (T6) and
tensoring fixed spaces gives
\[
  1-|\operatorname{tr}V(g)/\dim V|
       \asymp\lambda(V(g))^2\asymp\min(1,b(g)).
\]
The absolute trace bound also controls $\lambda(V(g))^2$
by a constant times $\lambda(V(g)\otimes U(g))^2$.
The triangle inequality through $I\otimes U(g)$ now gives
\[
  \lambda(V(g)\otimes U(g))^2
             \asymp\min(1,b(g))+\lambda(U(g))^2 .
\]
Independently retain each letter of each permutation with
probability $1-e^{-\delta}$ for its factor. The joint label
of images differs with probability $1-e^{-b(g)}$ for relative
element $g$. Tensor its unit basis vector with a random unit
vector for $U$ sampled by the irreducible and primitive block
procedure of (T2). Distinct labels give squared distance two,
equal labels give the block movement. Thus the expectation
has the required order and each nonzero distance is at least
$c/E$.

Finally write $x=rh$ with a fixed representative $r$ for
each left coset of $H_0$ in $G$. Use this map on $h$ in a
separate orthogonal space for each $r$. Different cosets cost
a constant as required by the two stabilizer tests. Averaging
over $W$ finishes the proof. No splitting of $G$ was used.

\subsection{One simple factor admits a single Hilbert map}

For one nonalternating simple factor all nonzero distances
are comparable by (T2) and the character ratio bound. For
$A_l$, average the threshold kernel at radius $R$ as before
and multiply squared distances by $R^2$. By (T6) the result
is comparable to a nonnegative sum $F_R(s)$ of functions
$\min(1,\delta s)$ of support size. Consequently
$D(g,1)^2\asymp_K F(s(g))$ for $F=\sup_R F_R$ by testing at
$R=D(g,1)$. Here $F$ is nondecreasing and $F(t)/t$ is
nonincreasing for positive $t$.

Take the least concave majorant of the values of $F$ on
$0,\ldots,l$. It lies below $2F$ there. Indeed in a convex
combination of arguments of mean $t>0$, those at most $t$
contribute at most $F(t)$ and the rest at most
$(F(t)/t)t$. The majorant is nondecreasing and zero at zero.
Taking differences of its successive slopes expresses it as
a nonnegative sum of $\min(t,j)$ for $1\le j\le l$.
Each is comparable to a squared Hilbert distance by the label
test with weight $1/j$ on every letter, scaled in squared
distance by $j$. An orthogonal sum gives the result.

\subsection{A product that attains the logarithmic loss}

Return to the graph in Section~\ref{sec:layers}, putting
one nontrivial finite group at each site instead of one bit.
The groups can all be different. The
functions $p_i$ still count disagreement of descendant lists.
Use exactly the same distances $d,D$ with the same floor at
one. The threshold construction there uses only equality of
labels and hence works unchanged. Bi-invariance follows since
multiplying both arrays on either side preserves the set of
differing entries.

Choose any two distinct elements at each site. The resulting
subset is isometric to the binary arrays. The random step $Y$
of (L2) and the flips $g_i$ now act on that subset. They need
not be translations in the ambient product.
Apply Section~\ref{sec:higher} with this step, row zero and
these flips for $1\le i\le m$. Indeed (L2) is exactly the
one-gap input for the signed-power argument. The averages
commute with the step and the geometric convolution is unchanged.
For a noncontracting map $F$ of $D$ into $L_q$ of distortion $C$,
$2\le q<\infty$, this gives
\[
    m^{1/q}\lesssim_q
      (\mathbb E_{x,Y}\|F(x+Y)-F(x)\|_q^q)^{1/q}\le C.
\]
It follows also that $c_1(d)\gtrsim m$ since every $L_1$
distance is squared Hilbert distance. Conversely $c_1(d)\le m+2$
by adding the $m+1$ weighted equality tests and the discrete metric.
This even gives $c_q(D)\le(m+2)^{1/q}$ for $q\ge2$ on this
example. Take the square root of each test separately, embed
those Hilbert distances isometrically into $L_q$ by Gaussian
projection and take their $\ell_q$ sum.

For general large $r$ take the largest $m$ with
$(m+1)2^m\le r$. Give the remaining factors one equilateral
metric of distance one on their product and take the maximum.
This keeps an absolute threshold constant by adjoining an
equilateral summand. Since $m\asymp\log r$ this proves the lower
bound for the prescribed product.

\subsection{A logarithmic bound independent of the factor sizes}

We prove the stated upper bound in terms of the number $r$ of
simple factors. We can assume $r\ge1$. Write $s_j$ for the
support size on an alternating factor and for the indicator
of a nonidentity element on any other factor. In this subsection
$s=(s_j)$ is this vector of sizes. Its coordinates range from
zero to $M_j$, where $M_j$ is the degree or one, respectively.
Every integer from three through the degree occurs on an
alternating factor. Use an odd cycle, or an even length cycle
of length two less together with a transposition.

For every dyadic $R>0$, use the threshold kernel at distance
$\sqrt R$. The character calculation above gives a random
vector of nonnegative weights $a_j$, depending on $R$, such that
\[
 \Phi_R(s)=R\,\mathbb E\min\left(1,\sum_j a_j s_j\right),
 \qquad f(s)=\sup_R\Phi_R(s)
\]
satisfy $f(s)\asymp_K D^2$ on group differences. Indeed sample
the irreducible representation. A trivial tensor factor has
weight zero. On an active alternating factor use the weight
$\delta$ from (T6), and on any other active factor use weight
one by the character ratio bound. Multiplying normalized traces
gives the comparison as in the estimate for $b$.
Each $\Phi_R$ is bounded by a constant times $D^2$ and is at
least $c_K R$ for $D^2\ge R$. In particular we can fix $A\ge2$
depending only on $K$ so that for every realizable $s$,
\[
        f(s)\ge A R\quad\Longrightarrow\quad
           \Phi_R(s)\ge 2R/A .                                 \tag{T9}
\]
We also use these functions on the full real box
$0\le s_j\le M_j$. They are coordinatewise nondecreasing and
subadditive there, and scale up by at most the dilation factor.
The function $f$ is finite by comparison to the largest
realizable vector. It is continuous, including at zero, because
the large $R$ kernels can be taken constant when $\sqrt R$
exceeds the diameter, and $\Phi_R\le R$ at the small end.

The difficulty is that even a tiny movement on a large
alternating factor can be charged at many larger scales.
We will make the maps linear on those movements and keep
only increases in their coefficients.

\paragraph{Making the small movements linear.}
Put $f_j(t)=f(te_j)$, where $e_j$ is the $j$th coordinate vector.
At price $R$ discard the entire $j$th coordinate if
$f_j(M_j)\le R/(Ar)$. Otherwise take the largest $T_j$ with
$f_j(T_j)=R/(Ar)$ and set $a_j$ to zero on outcomes where
$a_jT_j>1$. In either case the cost in $\Phi_R$ is at most
$R/(Ar)$ by testing the coordinate alone at $M_j$ or $T_j$.
Denote the resulting function by $\Psi_R$ and the remaining
weights by $\alpha_j$. Write $b_{Rj}=R\,\mathbb E\alpha_j$.
Thus
\[
  \Phi_R-R/A\le\Psi_R\le\Phi_R,\qquad
  \Psi_R(s)\le\sum_j b_{Rj}s_j .
\]
The last inequality is an equality whenever $R\ge Ar^2 f(s)$.
Indeed for each retained coordinate $s_j\le T_j$, and
$\alpha_js_j\le s_j/T_j\le Ar f_j(s_j)/R\le 1/r$.
At $r=1$ the choice of the largest $T_j$ covers equality.

\paragraph{Keeping only new coefficients.}
Take $H$ the least power of two exceeding $8A^3 r^3$.
Split the dyadic prices into $\log_2 H$ lists of ratio $H$.
Within each list replace $b_{Rj}$ by
\[
     d_{Rj}=\big(b_{Rj}-\sup_{U>R}b_{Uj}\big)_+ ,
\]
where the supremum is over that list. For sufficiently large
prices all coordinates have already been discarded. Thus
$\sum_{U\ge R}d_{Uj}=\sup_{U\ge R} b_{Uj}$. Multiply the random
weights $\alpha_j$ by $d_{Rj}/b_{Rj}$, using zero for a zero
denominator, to obtain $\Theta_R$ from $\Psi_R$.
The loss is at most $\sum_j s_j\sum_{U>R}d_{Uj}$.

For a nonzero realizable $s$ choose $f(s)/(2A)<R\le f(s)/A$.
By (T9), $\Psi_R(s)\ge R/A$. All higher prices in its list
are linear at $s$, so the preceding loss is paid in full by
their $\Theta_U(s)$. Thus the sum for this list is at least
a constant times $f(s)$.

\paragraph{One intermediate price controls the entire tail.}
Fix any list. Prices below $f(s)$ cost at most $2f(s)$ by
geometric summation. There is at most one price in
$[f(s),H f(s))$, also costing at most $f(s)$. For the rest
we must bound
\[
     \sum_j s_j \sup_{U\ge H f(s)} b_{Uj}.
\]
The largest coefficients may come from different prices.
Take one dyadic $R_*$ in $[Ar^2 f(s),2Ar^2 f(s))$ across
all the lists. We claim
$b_{Uj}\lesssim_A b_{R_*j}$ whenever $U\ge H f(s)$ and $s_j>0$.

Indeed suppose $b_{Uj}>0$. Then
$f_j(M_j)>U/(Ar)>2A R_*$ and $f_j(s_j)\le f(s)<A R_*$.
Choose $t$ between $s_j$ and $M_j$ with $f_j(t)=A R_*$ and
round it up to a realizable integer $t'$. Since $s_j>0$,
$t'\le2t$. Hence $A R_*\le f_j(t')\le 2A R_*$.
At $U$ this lies below the deletion threshold $U/(Ar)$, so
$t'\le T_j$ there. Testing just this coordinate gives
\[
 b_{Uj}t'=\Psi_U(t'e_j)\le 2A R_*,
 \qquad b_{R_*j}t'\ge\Psi_{R_*}(t'e_j)\ge R_*/A
\]
by (T9). This proves the claim. The whole tail is bounded by
a constant times $\sum_j b_{R_*j}s_j=\Psi_{R_*}(s)\le f(s)$.

Each $\Theta_R$ is comparable to a squared Hilbert distance by
the random label construction. Sum orthogonally within each
list and then take the $\ell_q$ sum of the lists after Gaussian
projection. Every list costs $O_K(D)$ in length and one attains
$\Omega_K(D)$. This gives $O_{K,q}((1+\log r)^{1/q})$ distortion
for $2\le q<\infty$.

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared them with earlier results and wrote
the exposition. Separate AI readers examined the layered graph,
the quotient and its Gaussian transfer, and the original group
estimates. The normal subgroup argument is a later extension.
The paper has not received external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{DHP19}

\bibitem[DHP19]{dhp}
Hulya Duyan, Zolt{\'a}n Halasi, and K{\'a}roly Podoski.
\newblock Random bases for coprime linear groups, 2019.
\newblock URL: \url{https://arxiv.org/abs/1903.00692v1}.

\bibitem[DLP12]{dlp}
Jian Ding, James~R. Lee, and Yuval Peres.
\newblock Markov type and threshold embeddings, 2012.
\newblock URL: \url{https://arxiv.org/abs/1208.6088}.

\bibitem[KN18]{kn}
Subhash Khot and Assaf Naor.
\newblock The {Andoni--Krauthgamer--Razenshteyn} characterization of sketchable norms fails for sketchable metrics, 2018.
\newblock URL: \url{https://arxiv.org/abs/1810.04321}.

\bibitem[NY17]{ny}
Assaf Naor and Robert Young.
\newblock Vertical perimeter versus horizontal perimeter, 2017.
\newblock URL: \url{https://arxiv.org/abs/1701.00620}.

\end{thebibliography}
\end{document}